\documentclass[aps,prl,reprint,10pt,superscriptaddress,amsmath,amssymb,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{mathtools}
\usepackage{amsthm}
\usepackage{xcolor}
\definecolor{navy}{HTML}{104E79}
\usepackage[bookmarksnumbered=true,colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Fusion of Scalar Increments in the Three-Dimensional Kraichnan Flow},
  pdfauthor={Jiaxu Wen}
}

\AtBeginDocument{\setcounter{secnumdepth}{2}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\dd}{\mathbf{d}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Sym}{\operatorname{Sym}}

\begin{document}

\title{Fusion of Scalar Increments in the Three-Dimensional Kraichnan Flow}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.0.0, 1 January 2027}

\begin{abstract}
Two short passive-scalar increments transported by the same three-dimensional Kraichnan velocity field acquire their separate moment exponents up to the distance between them and the total-order exponent beyond it. We prove a positive leading equivalent for repeated even powers, uniformly in all directions and without restricting the ratio of the two lengths, and give matching bounds down to contact. Along a finite tree of merging groups, each even group contributes a shape functional. For signed increments the expansion is additive. For every velocity roughness $0<\xi<1$ we construct a sequence of triangles for which both the leading local projection and the exact local covariance stay nonzero, yet the magnitude of the joint moment exceeds both multiplicative predictions by unbounded factors. For even $p$ and integer $k\ge2$, continuum integrals and cubic mesh sums of normalized powers converge in $L^k$ on all continuous compactly supported tests to a common random measure exactly when $kz_p-z_{kp}<3(k-1)$, where $z_p$ is the order-$p$ structure-function exponent. For $1<\xi<2$, two fixed absolute jumps instead have probability $(st/d)^{M+o(1)}$, where $s,t$ are the lengths, $d$ is the largest of these and the base separation, and $M$ is the saturation limit. The same logarithmic law holds for two volume marks, even in concentric balls.
\end{abstract}

\maketitle

\section{Introduction and Model}
\label{sec:intro}

Consider two short dye contrasts in the same snapshot of a turbulent flow. How much more strongly are they correlated when we bring their bases closer together? If the lengths $s,t$ are both much shorter than the base separation $R$, the product of even powers $p,q$ picks up the scale factors $(s/R)^{z_p}$, $(t/R)^{z_q}$ and $R^{z_{p+q}}$ [Fig.~\ref{fig:fusion}(a)]. We show that their coefficient is strictly positive and independent of all three directions, even when one contrast is measured on a much finer scale than the other.

The fusion rule of L'vov and Procaccia~\cite[Eq.~(7)]{LvovProcaccia1996} predicts a local factor for each group and an outer function of the remaining coordinates. Their many-group formulation for velocity differences~\cite[Sec.~II F, Eq.~(2.28)]{LvovProcaccia1996PRE} stresses that the outer function need not be a lower-order correlator. For the passive scalar in the rapid-change model~\cite{Kraichnan1968,Kraichnan1994}, early zero-mode calculations treated four and then $N$ points~\cite{GawedzkiKupiainen1995,BGK96}. The two-pair analysis of Chertkov \emph{et al.}~\cite[Sec.~III, Eqs.~(3.15)--(3.19)]{Chertkov1995} distinguished additive, mixed and angular terms. Other approaches use operator products~\cite[Sec.~IV]{Adzhemyan1998} or angular sectors~\cite[Sec.~IV C]{Arad2000}. Conditional-statistics experiments~\cite[Eqs.~(9)--(16)]{Ching1996} and two-dimensional simulations~\cite[Eqs.~(8)--(13), Fig.~4]{Fairhall1997} test dissipation and matching relations.

Here we ask when the proposed product is a relative equivalent. For signed contrasts, moving one vertex of a triangle can nearly cancel the local projection [Fig.~\ref{fig:fusion}(b)]. We show how the displacement of the short chords relative to the distant group can then dominate even the exact local covariance. We also ask what the fusion hierarchy predicts for a single image: spatial averages of powers and joint occurrences of large contrasts probe different parts of the law.

\subsection{Governing equations and scaling baseline}
\label{sec:model}

Consider the passive scalar $\theta$ on $\R^3$ solving the Stratonovich stochastic partial differential equation
\begin{equation}
\label{eq:spde}
\partial_t\theta + u\cdot\nabla\theta = \kappa\Delta\theta + f,
\end{equation}
where the incompressible velocity $u$ and the large-scale source $f$ are independent, homogeneous, centered Gaussian fields white in time. Suppressing the temporal delta function $\delta(t-t')$, their spatial covariances are
\begin{align}
\widehat{D}_{m,ij}(k) &= D_0(|k|^2 + m^2)^{-(3+\xi)/2}(\delta_{ij} - \hat{k}_i\hat{k}_j), \label{eq:velcov} \\
C_L(x) &= C(x/L), \label{eq:forcecov}
\end{align}
with roughness parameter $0<\xi<2$, constants $D_0,L>0$, and unit wavevector $\hat{k} = k/|k|$. The forcing covariance $C$ is real, radial, smooth, rapidly decreasing, and positive definite, normalized by $C(0)=1$; we write $C_{\mathrm{rad}}(|x|) = C(x)$.

Starting from zero initial data, we take the stationary limit $t\to\infty$, then remove the infrared mass $m\downarrow 0$, and finally take the zero-diffusivity limit $\kappa\downarrow 0$. Set $g = 2-\xi \in (0,2)$ and let $A>0$ denote the limiting longitudinal coefficient of $D_m(0)-D_m(x)$, i.e., $A=\lim_{m\downarrow0}e^T[D_m(0)-D_m(e)]e$ for any unit $e$, with inverse Fourier measure $d^3k/(2\pi)^3$. Measuring length, time, and scalar amplitude in the units $L$, $L^g/A$, and $(L^g/A)^{1/2}$, respectively, we define for a unit vector $e\in S^2$ and dimensionless baseline $s>0$ (physical length $Ls$) the increment and structure functions
\begin{align}
Y_s(x,e) &= \theta(x+se) - \theta(x), \quad X_s(x,e) = |Y_s(x,e)|, \label{eq:incdef} \\
S_p(s) &= \E[X_s(x,e)^p] \sim K_p s^{z_p}, \quad M = \sup_{p\in 2\N} z_p. \label{eq:spdef}
\end{align}
Every exponent $z_p = \zeta_p$ is extracted at fixed positive even order $p\in 2\N$ before taking any order limit.

Rubtsov~\cite[Theorem~1.7]{RubF} obtained angle-averaged even-order laws for the forced whole-space scalar at sufficiently small $\xi$ depending on order and dimension, taking infinite integral scale before stationarity in that case. D'Ambrosio~\cite[Theorem~1, Eqs.~(2)--(3)]{DA} proved the fixed even-order laws, strict discrete concavity and the saturation threshold in all $d\ge2$, including anisotropic forcing. We use the following three-dimensional versions and their transport estimates:
\begin{itemize}
\item \emph{Fixed-order intermittency}~\cite[Theorem~1 and Supplement~S1--S4]{Wen2026W}: For every $p\in 2\N$, $K_p = K_p(C,\xi) > 0$, $z_0 = 0$, $z_2 = g$, and the increments $z_p - z_{p-2}$ are strictly positive and strictly decreasing. The exponents $z_p$ are independent of the forcing profile $C$.
\item \emph{High-order saturation}~\cite[Theorem~1]{Wen2026S}: The sequence $(z_p)$ grows sublinearly without bound for $0<\xi\le 1$, whereas $M < \infty$ for $1<\xi<2$, with $M>3$ on a right neighborhood of $\xi=1$.
\end{itemize}
In particular, strict discrete concavity gives
\begin{equation}
\label{eq:alpha}
\alpha_{pq} = z_p + z_q - z_{p+q} > 0
\end{equation}
for all positive even integers $p,q$.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{fusion.pdf}
\caption{Which factors survive fusion? (a) Two increments with arbitrary directions and lengths $s,t\ll R$. The schematic tree shows the scale factors in Theorem~\ref{thm:twosite}. Each short branch contributes its own exponent; the common branch carries the sum of the orders. (b) Analytic projection $H(\phi)=1-\tfrac12[2\sin(\phi/2)]^g$ for a signed pair of unit chords at a common base, with $g=3/2$ ($\xi=1/2$). The inset shows the zero at $\phi_*=2\arcsin(2^{-1/3})$. Theorem~\ref{thm:triangle} constructs angles approaching this zero while both local predictions remain nonzero.}
\label{fig:fusion}
\end{figure*}

Detailed proofs are in the Supplemental Material (SM), Secs.~1--9, Eqs.~(1)--(42). For references with arXiv versions, locators refer to the versions listed below.

\section{Uniform Positive Two-Site Law}
\label{sec:twosite}

Write $R=|x-y|$ and use $\asymp$ for two-sided bounds up to positive constants.

\begin{theorem}[Uniform positive two-site crossover]
\label{thm:twosite}
Fix positive even integers $p,q\in 2\N$, and use $\alpha_{pq}$ from Eq.~\eqref{eq:alpha}. As $s/R, t/R, R \to 0$ jointly,
\begin{equation}
\label{eq:twosite}
\frac{\E[X_s(x,e)^p X_t(y,f)^q]}{s^{z_p}t^{z_q} R^{-\alpha_{pq}}}
\to K_{p+q}B_{p,q}>0.
\end{equation}
The limit is uniform in the unit vectors $e,f\in S^2$ and the separation direction $(y-x)/R \in S^2$, with no restriction on the length ratio $s/t$. The coefficient $B_{p,q}(\xi)>0$ depends solely on the velocity model and is given by Eq.~\eqref{eq:Bdef} below.

Moreover, setting the clipped effective separation $d = \min\bigl(1,\max(s,t,R)\bigr)$, there exist constants $C_1, C_2 > 0$ depending only on $\xi, C, p, q$ such that
\begin{equation}
\label{eq:twosite_ub}
\E\bigl[X_s(x,e)^p X_t(y,f)^q\bigr] \le C_1\, s^{z_p} t^{z_q} d^{-\alpha_{pq}}
\end{equation}
for all $0 < s,t \le 1$, all $R \ge 0$, and all $e,f \in S^2$, and
\begin{equation}
\label{eq:twosite_lb}
\E\bigl[X_s(x,e)^p X_t(y,f)^q\bigr] \ge C_2\, s^{z_p} t^{z_q} d^{-\alpha_{pq}}
\end{equation}
whenever $\max(s,t,R)$ is sufficiently small.
\end{theorem}

In the separated regime, convergence is uniform in all three unit directions. Thus angular averages carry the identical coefficient $K_{p+q} B_{p,q}(\xi)$, and dividing by the single-site structure functions yields the normalized enhancement
\begin{equation}
\label{eq:twosite_ratio}
\frac{\E[X_s^p X_t^q]}{S_p(s)S_q(t)}\sim \frac{K_{p+q} B_{p,q}}{K_p K_q} R^{-\alpha_{pq}}.
\end{equation}
In the contact and overlapping regime $s\le t$ and $R = O(t)$ with $t$ sufficiently small, Eqs.~\eqref{eq:twosite_ub}--\eqref{eq:twosite_lb} give the comparison
\begin{equation}
\label{eq:contact_equiv}
\E\bigl[X_s(x,e)^p X_t(y,f)^q\bigr] \asymp s^{z_p} t^{z_{p+q}-z_p},
\end{equation}
uniformly across parallel, antiparallel, coincident, and overlapping endpoint geometries. Here the short increment acquires its separate exponent $z_p$ up to the larger increment length $t$, after which both merge into a single $(p+q)$-slot cluster.

\subsection{Common backward transport and single-group projection}
\label{sec:transport}

The mechanism underlying Theorem~\ref{thm:twosite} is the representation of scalar differences through the backward stochastic flow of kernels~\cite[Theorem~2.4.1]{LeJanRaimond2004}, here in the relative construction of Refs.~\cite{Wen2026W,Wen2026S}. Denote by $\cK_a(x)$ the conditional backward endpoint distribution at age $a>0$ starting from $x\in\R^3$, and write $\cK_a\eta = \int \cK_a(x)\,\eta(dx)$ for a signed measure $\eta$. Distinct probes, even released from coincident points, are conditionally independent samples from the same realization of $\cK_a$, and independent time intervals compose in law. Splitting backward time at any deterministic age cut decomposes the scalar pairing $\theta(\eta) = \int \theta(x)\,\eta(dx)$ into a young Gaussian forcing contribution (conditional on transport, with covariance density $\iint C(u-v)(\cK_a\eta_1)(du)(\cK_a\eta_2)(dv)\,da$) plus the pairing of the transported measure $\cK_a\eta$ against an independent older copy of the stationary field $\theta$. All fixed-order point moments of the stationary field are finite (Ref.~\cite{Wen2026W}, Supplement S1; Ref.~\cite{Wen2026S}, Supplement Sec.~2).

In the dimensionless units of Sec.~\ref{sec:model}, the velocity covariance difference is
\begin{equation}
\label{eq:dmatrix}
\dd(x) = |x|^\xi\Bigl[\Bigl(1 + \frac{\xi}{2}\Bigr) I - \frac{\xi}{2}\hat{x}\hat{x}^T\Bigr],
\qquad \dd(0) = 0.
\end{equation}
Adjoining one extra ordinary tracer as a moving \emph{anchor}~\cite[Eq.~(3)]{Dombre} and expressing all other particle positions relative to it produces continuous martingales with cross-variation matrix $\dd(x_i)+\dd(x_j)-\dd(x_i-x_j)$ per unit time. The associated $j$-particle relative heat semigroup $P_a^{[j]}$ is selected by the vanishing-diffusivity limit, immediately separates coincident starts, and is symmetric in Lebesgue measure off diagonals. For any single pair $(U_a,V_a)$, the radial power $y = |U_a-V_a|^g$ has generator $g^2 y\partial_{yy} + 3g\partial_y$~\cite[Eqs.~(B5)--(B9)]{Wen2026W} and closed exponential transform
\begin{equation}
\label{eq:exptrans}
\E_v\bigl[e^{\lambda |U_a-V_a|^g}\bigr]
= (1 - g^2 a\lambda)^{-3/g} \exp\bigl(\frac{\lambda v}{1 - g^2 a\lambda}\bigr),
\end{equation}
valid for $\lambda < (g^2 a)^{-1}$ with $v = |U_0-V_0|^g$ (SM, Sec.~1.1, Eq.~(1)). By the martingale maximal inequality and Eq.~\eqref{eq:exptrans}, over age $O(r^g)$ a pair of initial separation $d_0$ moves in relative coordinates by at most $C_k r^{g/2}(d_0+r)^{\xi/2}$ in every fixed $L^k$, including for the time supremum.

For $j$ particles relative to an anchor, let $P_a^{[j]*}$ be the forward action of the anchored heat law on measures and $D_b$ the pushforward by $x\mapsto bx$. By scaling, the renormalized transport semigroup $T_b^{[j]} = D_{1/b} P_{b^g-1}^{[j]*}$ satisfies $T_b^{[j]} T_c^{[j]} = T_{bc}^{[j]}$ for $b,c\ge 1$. For even $j$, acting on symmetric densities of zero marginal integral in every slot in the exponentially weighted Hilbert space $L^2\bigl(\exp(2a\sum |x_i|^g)\,dx\bigr)$ with $a = (8 j g^2)^{-1}$, Ref.~\cite[Eqs.~(B23), (P11)--(P13), (S3)--(S4)]{Wen2026W} provides the spectral projection
\begin{equation}
\label{eq:proj}
\begin{gathered}
b^{z_j} T_b^{[j]} = \mu_j H_j + O(b^{-\sigma_j}),\\
H_j\bigl((\delta_e-\delta_0)^{\otimes j}\bigr) = H_j(\mu_j) = 1,
\end{gathered}
\end{equation}
with spectral gap $\sigma_j > 0$ and error in operator norm (SM, Sec.~1.2, Eq.~(2)). See also D'Ambrosio~\cite[Proposition~5, Eq.~(18)]{DA} for a rank-one limit in logarithmic time. Letting $b\to\infty$ in $b^{z_j} T_b^{[j]} T_c^{[j]} = b^{z_j} T_{bc}^{[j]}$ gives the exact eigenfunctional identity $H_j T_c^{[j]} = c^{-z_j} H_j$ for every $c\ge 1$.

Two essential obstacles stand between the single-group spectral gap~\eqref{eq:proj} and Theorem~\ref{thm:twosite}. First, reaching separation $R$ from local scales $s,t$ spans arbitrarily many octaves, with random motion of the group centers and unrestricted length ratio $s/t$; even a relative defect of order $c/j$ on the $j$th octave could accumulate into a diverging power of $\log(R/s)$. Second, strict positivity of single-group even moments does not imply strict positivity of mixed merger functionals: a toy random functional that picks either coordinate of a two-vector with probability $1/2$ has strictly positive even moments on every nonzero vector, yet zero mixed moments on the two coordinate axes. Section~\ref{sec:proofs} explains how weighted pre-contact decoupling, scale-class induction, exponentially weighted renewal bounds, and volume-preserving rearrangements overcome both obstacles.

\section{Multiscale Expansion and Finite Merger Trees}
\label{sec:trees}

For a dipole $f = \delta_v - \delta_w$, write $\theta(f) = \theta(v) - \theta(w)$, let $\tau_x$ denote spatial translation by $x$, and write $H_j(f_1,\dots,f_j)$ for the evaluation of $H_j$ in Eq.~\eqref{eq:proj} on the symmetrized tensor product $\Sym\bigotimes_{a=1}^j f_a$ (interpreted via one smoothing step on point inputs). A superscript in brackets, $v^{[k]}$, denotes $k$-fold repetition.

\begin{proposition}[Single-group law]
\label{prop:single}
For fixed even $j\ge 2$ and dipoles $f_1,\dots,f_j$ with bounded endpoints, uniformly as $R\downarrow 0$,
\begin{equation}
\label{eq:single_asymp}
R^{-z_j}\,\E\prod_{a=1}^j \theta(D_R f_a) \longrightarrow K_j\, H_j(f_1,\dots,f_j).
\end{equation}
The functional $H_j$ extends by multilinearity to zero-mass measures with sufficiently many polynomial absolute moments, is invariant under common translations and rotations, is homogeneous of degree $z_j$, and is statistically conserved by the shared backward kernel:
\begin{equation}
\label{eq:statcons}
\E\bigl[H_j(\cK_a f_1,\dots,\cK_a f_j)\bigr] = H_j(f_1,\dots,f_j)
\end{equation}
for every age $a>0$.
\end{proposition}

Equation~\eqref{eq:single_asymp} (SM, Sec.~4.1, Eq.~(13)) follows by telescoping one anchor with no passive factors and using Eq.~\eqref{eq:proj}; Eq.~\eqref{eq:statcons} (SM, Sec.~4.1, Eq.~(14)) polarizes Ref.~\cite[Eq.~(S4)]{Wen2026W} with $b^g-1 = a$, where homogeneity cancels $b^{-z_j}$. Thus $H_j$ is the exact $j$-slot angular shape functional and Lagrangian zero mode~\cite[Sec.~4, Eqs.~(4.1)--(4.3)]{Bernard1998} on zero-marginal inputs.

\subsection{Single merging scale with arbitrary local ratios}
\label{sec:singlescale}

Work in units of an outer length $R\downarrow 0$. Let finitely many centers $c_i \in \R^3$ vary in a bounded set with mutual distances bounded below by a fixed positive constant. At each center $c_i$, place an even number $j_i\ge 2$ of local dipoles $\tau_{c_i} D_{a_i} f_{ib}$ ($1\le b\le j_i$) with bounded local endpoints and independently shrinking inner scales $0 < a_i \to 0$. Adjoin $m\ge 0$ (even) outer dipoles $F_1,\dots,F_m$ with bounded endpoints in $R$-units; their endpoints may coincide with the centers $c_i$. Set $N = m + \sum_i j_i$ and $Z = \sum_i z_{j_i}$, and let
\begin{equation}
\label{eq:FRdef}
\begin{aligned}
\cF_R &= \E\biggl[\prod_{i,b}\theta(D_R\tau_{c_i}D_{a_i}f_{ib})\\
 &\hspace{3.6em}{}\times\prod_{b=1}^m\theta(D_R F_b)\biggr].
\end{aligned}
\end{equation}

To define the merger coefficient, evolve one anchor per center $c_i$ jointly under the velocity heat flow for age $\lambda^g$ in $R$-units, obtaining random positions $A_i$ modulo global translation. Attach each outer dipole $F_b$ rigidly to any chosen anchor $A_{i(b)}$, denoting the rigidly translated dipole by $F_b^A$.

\begin{theorem}[One merger]
\label{thm:singlescale}
As $R\downarrow 0$ and $\max_i a_i \to 0$ independently (with no restriction on the ratios $a_i/a_{i'}$), uniformly on compact sets of separated centers and bounded endpoints,
\begin{equation}
\label{eq:singlescale}
\frac{\cF_R}{R^{z_N}\prod_i a_i^{z_{j_i}}}
=K_N B\prod_i H_{j_i}(f_{i1},\ldots,f_{ij_i})+o(1),
\end{equation}
where $B=B(\{c_i,j_i\}; F_1,\ldots,F_m)$ is defined by
\begin{equation}
\label{eq:Bdef}
\begin{aligned}
 B&=\lim_{\lambda\downarrow0}\lambda^{-Z}\E_A H_N\biggl(
 \bigotimes_i\tau_{A_i}D_\lambda\mu_{j_i}\\
 &\hspace{9em}{}\otimes\bigotimes_{b=1}^m F_b^A\biggr).
\end{aligned}
\end{equation}
Here $H_N$ contracts the centered kernel against all slots of the tensor. The coefficient $B$ depends only on the velocity model, is independent of the choice of anchor assignments for $F_b$, is continuous on separated centers, is homogeneous of degree $z_N - Z$ in all outer coordinates, and satisfies $B = 1$ for one center with $m=0$. For any configuration in which the outer dipoles consist of even repetitions of nonzero dipoles (including $m=0$),
\begin{equation}
\label{eq:Bpos}
B\bigl(\{c_i,j_i\}; F_1,\dots,F_m\bigr) > 0.
\end{equation}
\end{theorem}

The full proof of Eqs.~\eqref{eq:singlescale}--\eqref{eq:Bpos} is given in SM, Sec.~4.2, Eqs.~(15)--(17) and Sec.~5, Eqs.~(18)--(23). For two centers at unit distance with charges $p,q$ and $m=0$, rotation and translation invariance reduce $B$ to the velocity constant $B_{p,q}(\xi) > 0$ of Theorem~\ref{thm:twosite}. Moreover, applying Proposition~\ref{prop:single} at fixed shape before sending inner scales to zero gives the same expansion~\eqref{eq:singlescale} with $\cF_R / (R^{z_N} K_N)$ replaced directly by $H_N$ evaluated in $R$-units.

\subsection{Iterated fusion on a finite tree}
\label{sec:finitetree}

Consider next a fixed finite rooted tree of spatial clusters. Assign each node $v$ a length scale $l_v > 0$ such that the root length tends to zero and $l_w/l_v \to 0$ for every child $w$ of $v$, without imposing any synchronization between length ratios on distinct branches. At each node $v$, place a fixed even number $m_v \ge 0$ of direct dipoles with bounded endpoints in $l_v$-units and place its child centers in a bounded set with uniform positive mutual separation in $l_v$-units; each child subtree is inserted by translation to its center and dilation by $l_w/l_v$. Assume every subtree carries a positive even total number $n_v$ of slots, and denote the total slot count at the root by $N$. Write $w\prec v$ for an immediate child. At each node $v$, let $B_v$ denote the merger coefficient~\eqref{eq:Bdef} evaluated on the child centers (with charges $n_w$) and direct dipoles of $v$, or $H_{n_v}$ evaluated on the direct dipoles when $v$ is a leaf.

\begin{theorem}[Finite-tree fusion]
\label{thm:tree}
Under the stated scale hierarchy and bounded geometries with the stated child gaps, uniformly as the root length and all child-to-parent ratios $l_w/l_v$ tend to zero,
\begin{equation}
\label{eq:tree}
\E\prod_{\rm slots}Y =\prod_v l_v^{\,z_{n_v}-\sum_{w\prec v}z_{n_w}}
\Bigl(K_N\prod_v B_v+o(1)\Bigr).
\end{equation}
\end{theorem}

The proof proceeds by induction on the number of comparability classes of node lengths (SM, Sec.~6.2, Eq.~(25)), collapsing the smallest terminal class to an intermediate scale $l = \lambda b$ and decoupling distinct second-class parents via the pre-contact factorization of Sec.~\ref{sec:decoupling}. Unary nodes carrying no direct dipoles may be omitted. For even repetitions of nonzero local dipoles, Eq.~\eqref{eq:Bpos} and mixed positivity at leaves ensure that every factor $B_v$ is strictly positive, yielding uniform two-sided comparisons on compact nondegenerate geometries.

\subsection{Additive versus relative equivalence}
\label{sec:scope}

Write any correlation in Theorem~\ref{thm:singlescale} or Theorem~\ref{thm:tree} as $J$, its positive scale factor as $\mathcal N$, and its leading product of shape functionals and merger coefficients as $P$, so that Eqs.~\eqref{eq:singlescale} and~\eqref{eq:tree} take the additive form
\begin{equation}
\label{eq:addform}
\frac{J}{\mathcal N} = P + o(1).
\end{equation}
On any fixed geometry with $P \ne 0$, and uniformly on any compact set of admissible shapes avoiding the zero locus of $P$, continuity of $H_j$ and $B$ ensures $\inf |P| > 0$; dividing Eq.~\eqref{eq:addform} by $P$ yields the relative equivalent
\begin{equation}
\label{eq:relform}
\frac{J}{\mathcal N P} = 1 + o(1)
\end{equation}
uniformly. In Eq.~\eqref{eq:singlescale}, replacing each physical local factor $K_{j_i}(R a_i)^{z_{j_i}} H_{j_i}$ by the corresponding actual local signed structure function via Eq.~\eqref{eq:single_asymp} preserves Eq.~\eqref{eq:relform} on such compact zero-free sets, with outer multiplier $(K_N B / \prod_i K_{j_i}) R^{z_N - \sum z_{j_i}}$---matching the structure of Ref.~\cite[Eq.~(7)]{LvovProcaccia1996} as a function of the outer geometry rather than the moment of the remaining slots alone.

For a varying family of shapes whose leading product $P_n$ approaches zero, however, relative equivalence $J_n/(\mathcal N_n P_n) \to 1$ requires the additive remainder in Eq.~\eqref{eq:addform} to be $o(|P_n|)$. Pointwise nonvanishing $P_n \ne 0$ at every scale cannot replace the compact-set hypothesis in the uniform assertion.

\section{Signed increments and directional cancellation}
\label{sec:signed}

Geometric identities can expose subleading terms when symmetry suppresses a multiplicative prediction, as Benzi, Biferale and Toschi showed for multiscale velocity correlations~\cite[Eqs.~(9)--(10), Fig.~2]{BBT}. Here even a product of two even groups can fail to give a relative prediction.

\subsection{Odd groups and exact conditional pairing}
\label{sec:odd}

For two single increments ($j_1 = j_2 = 1$) at $x$ and $y$ with $z = y-x$, $R = |z|$, and $n = z/R$, both local signed first moments vanish identically, so a multiplicative rule based on one-group factors carries no information. Stationarity instead yields the exact identity
\begin{align}
2\E[Y_s(x,e)Y_t(y,f)]&=S_2(|z-se|)+S_2(|z+tf|)\nonumber\\
&\quad-S_2(|z|)-S_2(|z+tf-se|).\label{eq:dip_exact}
\end{align}
Differentiating the exact radial representation of $S_2$~\cite[Eq.~(B15)]{Wen2026W} and integrating the mixed Hessian over the rectangle $[0,s]\times[0,t]$ gives, uniformly as $s/R, t/R, R \to 0$,
\begin{align}
\frac{2\E[Y_s(x,e)Y_t(y,f)]}{K_2 g s t R^{g-2}}
&=e\cdot f+(g-2)(e\cdot n)(f\cdot n)\nonumber\\
&\quad+O\bigl((s+t)/R+R^2\bigr)\label{eq:dip_asymp}
\end{align}
(SM, Sec.~6.3, Eq.~(26)). For transverse parallel baselines ($e=f\perp n$), the leading angular factor equals $1$ for every $g\in(0,2)$, whereas symmetric reversal of either midpoint-centered baseline averages the observable to zero.

More generally, for any finite collection of dipoles $\eta_1,\dots,\eta_N$, conditional Wick pairing on the Gaussian forcing~\cite[Supplement Sec.~2.2, Eq.~(8)]{Wen2026S} gives zero for odd $N$ and, for even $N$, the exact signed representation
\begin{equation}
\label{eq:wick}
\E\prod_{i=1}^N \theta(\eta_i)
= \E\sum_{\text{pairings }\pi}\prod_{(i,j)\in\pi} Q_{ij},
\end{equation}
where
\begin{equation}
\label{eq:Qij}
Q_{ij} = \int_0^\infty \iint C(u-v)\,(\cK_a \eta_i)(du)\,(\cK_a \eta_j)(dv)\,da
\end{equation}
(SM, Sec.~7, Eq.~(28)). Equation~\eqref{eq:wick} governs signed channels invisible to Eq.~\eqref{eq:singlescale}, and depends on the joint cross-covariances of a single realization of the kernels $\cK_a$ rather than on one-point exponents alone.

\subsection{A varying triangle with nonzero local factors}
\label{sec:triangle}

Restrict to $1 < g = 2-\xi < 2$ (that is, $0<\xi<1$) and fix a positive even integer $q\in 2\N$, with $\alpha = g + z_q - z_{q+2} > 0$. Take a unit vector $e\in S^2$ and let $f(\phi)\in S^2$ vary in a fixed plane through $e$ at angle $\phi\in(0,\pi)$ from $e$. Write
\begin{align}
w(\phi) &= |e - f(\phi)| = 2\sin(\phi/2), \label{eq:wphi} \\
H(\phi) &= H_2(\delta_e-\delta_0,\delta_{f(\phi)}-\delta_0) = 1 - \tfrac12w(\phi)^g. \label{eq:Hphi}
\end{align}
Equation~\eqref{eq:Hphi} follows from polarization $2ab = a^2 + b^2 - (a-b)^2$ together with rotation invariance and degree-$g$ homogeneity of $H_2$. As illustrated in Fig.~\ref{fig:fusion}(b) for $g = 3/2$, $H(\phi)$ decreases strictly from $H(0)=1$ to $H(\pi) = 1 - 2^{g-1} < 0$ because $g>1$. It has a unique zero at
\begin{equation}
\label{eq:phistar}
w_* = 2^{1/g},\quad \phi_* = 2\arcsin(2^{1/g - 1})\in(\pi/2,\pi),
\end{equation}
and this zero is simple:
\begin{equation}
\label{eq:Hprime}
H'(\phi_*) = -\frac{g}{2} w_*^{g-1} \cos(\phi_*/2) \ne 0.
\end{equation}
For fixed unit vector $f_0\in S^2$, fixed separation vector $u_*\in\R^3\setminus\{0\}$, and scales $s_n, t_n, R_n > 0$, define the signed $(q+2)$-point correlation, its positive fusion scale factor, and its exact local signed covariance by
\begin{align}
J_n(\phi) &= \E\bigl[Y_{s_n}(0,e)\,Y_{s_n}(0,f(\phi))\nonumber\\
 &\hspace{4em}{}\times Y_{t_n}(R_nu_*,f_0)^q\bigr],\label{eq:Jn}\\
N_n &= s_n^g t_n^{z_q} R_n^{-\alpha}, \label{eq:Nn} \\
L_n(\phi) &= \E\bigl[Y_{s_n}(0,e)\,Y_{s_n}\bigl(0,f(\phi)\bigr)\bigr]. \label{eq:Ln}
\end{align}
At fixed $\phi$ with $H(\phi)\ne 0$, Theorem~\ref{thm:singlescale} gives two natural multiplicative equivalents as $s_n/R_n, t_n/R_n, R_n \to 0$: the leading-projection product
\begin{equation}
\label{eq:pred_lead}
J_n^{\mathrm{lead}}(\phi) = K_{q+2} B_{2,q}(\xi)\, |u_*|^{-\alpha}\, N_n\, H(\phi),
\end{equation}
and the exact-local-covariance product
\begin{equation}
\label{eq:pred_loc}
J_n^{\rm loc}(\phi)=\frac{K_{q+2}B_{2,q}}{K_2}|u_*|^{-\alpha} N_n\frac{L_n(\phi)}{s_n^g}.
\end{equation}
Using $S_q(t_n)/K_q$ in place of $t_n^{z_q}$ in the second prediction changes its value by a factor tending to one.

\begin{theorem}[Unbounded relative error]
\label{thm:triangle}
Let $1<g<2$, let $q\in 2\N$, and fix unit vectors $e, f_0\in S^2$ and any positive sequence $(s_n,t_n,R_n)$ satisfying $s_n/R_n, t_n/R_n, R_n \to 0$ (with arbitrary ratio $t_n/s_n$). Then there exist a fixed vector $u_*\in\R^3\setminus\{0\}$, a fixed sign $\varepsilon\in\{+1,-1\}$, a subsequence (still indexed by $n$), a constant $c>0$, and angles $\phi_n\to\phi_*$ such that, replacing $(e,f(\phi_n))$ by $(\varepsilon e, \varepsilon f(\phi_n))$ in Eqs.~\eqref{eq:Jn} and~\eqref{eq:Ln}, the following hold.
\begin{enumerate}
\item Every factor in both multiplicative predictions is strictly nonzero at every $n$:
\begin{equation}
\label{eq:H_L_nonzero}
\begin{gathered}
0 < |H(\phi_n)|=o(s_n^2),\\
\frac{L_n(\phi_n)}{s_n^{g+2}}\to \frac{C_{\rm rad}''(0)}{5(g+2)}(1-w_*^2)>0.
\end{gathered}
\end{equation}
\item The true signed correlation satisfies the lower bound
\begin{equation}
\label{eq:Jn_lb}
\frac{|J_n(\phi_n)|}{N_n} \ge \frac{c}{2}\,\frac{s_n}{R_n}.
\end{equation}
\end{enumerate}
Consequently, both relative ratios $|J_n(\phi_n)/J_n^{\mathrm{lead}}(\phi_n)|$ and $|J_n(\phi_n)/J_n^{\mathrm{loc}}(\phi_n)|$ diverge at least as fast as $(s_n R_n)^{-1}\to\infty$, while $J_n(\phi_n)/N_n \to 0$ in agreement with the additive expansion~\eqref{eq:singlescale}.
\end{theorem}

\begin{proof}
Write $f_* = f(\phi_*)$ and $A_* = K_{q+2} B_{2,q} > 0$ (SM, Sec.~6.3).

\emph{Step 1: Distributional reversal limit at $\phi_*$.} For any $z\in\R^3$, define the two opposite triangle orientations
\begin{equation}
G_\pm(z) = \E\bigl[Y_s(0,\pm e)\,Y_s(0,\pm f_*)\,Y_t(z,f_0)^q\bigr].
\end{equation}
By $2ab=a^2+b^2-(a-b)^2$, twice this correlation is a signed sum of three positive two-site moments. Label each by $(a,b,\sigma)$ in
\begin{equation*}
 \{(e,e,1),\ (f_*,f_*,1),\ (e+f_*,e-f_*,-1)\}.
\end{equation*}
The first chord has midpoint $\pm sa/2$ and vector $sb$ up to sign; the distant chord has midpoint $z+tf_0/2$ and vector $tf_0$. Reversing the triangle leaves the midpoint-centered squares unchanged and acts purely by translation. Denote the absolute increment of vector $b$ centered at $x$ by $X^{\rm c}(x;b)$.

Let $\varphi \in C_c^\infty(\R^3\setminus\{0\})$ be any smooth compactly supported test function. Shifting variables to absorb the common distant midpoint shift $t f_0/(2R)$ moves $\varphi$ to $\varphi_R(u) = \varphi(u - t f_0/(2R))$, which converges to $\varphi$ in $C^1$ on a fixed compact subset of $\R^3\setminus\{0\}$. Moving the three small translations $\pm (s/2R)a$ onto $\varphi_R$ \emph{before} applying Theorem~\ref{thm:twosite} avoids differentiating any remainder and requires no bound on $t/s$:
\begin{align}
&\frac{\int \varphi(u)[G_+(Ru)-G_-(Ru)]\,du}{s^g t^{z_q}R^{-\alpha}(s/R)}\nonumber\\
&=\frac12\sum_{(a,b,\sigma)}\sigma\int D_a\varphi_R(v)\,P_b(v)\,dv,\\
&D_a\varphi_R(v)=\frac{\varphi_R(v+sa/(2R))-\varphi_R(v-sa/(2R))}{s/R},\nonumber\\
&P_b(v)=\frac{\E[X^{\rm c}(0;sb)^2 X^{\rm c}(Rv;tf_0)^q]}{s^g t^{z_q} R^{-\alpha}}.\nonumber
\end{align}
On the common compact set, $P_b(v)\to A_*|b|^g |v|^{-\alpha}$ uniformly, and $D_a\varphi_R(v)\to a\cdot\nabla\varphi(v)$ uniformly. Since $w_*^g=2$, the derivative coefficients combine to
\begin{equation}
e + f_* - w_*^g(e+f_*) = -(e+f_*).
\end{equation}
Integrating by parts yields the distributional limit
\begin{equation}
\label{eq:distlim}
\begin{aligned}
&\frac{\int \varphi(u)[G_+(Ru)-G_-(Ru)]\,du}{s^g t^{z_q}R^{-\alpha}(s/R)}\\
&\quad\to \frac{A_*}{2}\int\varphi(u)(e+f_*)\cdot\nabla |u|^{-\alpha}\,du.
\end{aligned}
\end{equation}
If $z$ is the midpoint of the second chord, the spherical average of $G_+-G_-$ vanishes exactly by inversion and evenness. The distributional limit is dipolar.

\emph{Step 2: Extracting a fixed separation direction via Baire's theorem.} Because $w_* < 2$, the vectors $e$ and $f_*$ are not antipodal, so $e+f_* \ne 0$. Hence $(e+f_*)\cdot\nabla |u|^{-\alpha} = -\alpha |u|^{-\alpha-2}(e+f_*)\cdot u$ maintains a constant sign and exceeds $4c/A_* > 0$ in modulus on a small closed ball $K$ inside the open half-space $\{(e+f_*)\cdot u > 0\}$, for some $c>0$. For the given sequence $(s_n,t_n,R_n)$, let $D_n(u) = [G_{+,n}(R_n u) - G_{-,n}(R_n u)] / [N_n (s_n/R_n)]$. Each $D_n$ is continuous on $K$ by the finite-moment bounds and H\"older's inequality. For every $m\ge 1$, the relatively open set $U_m = \bigcup_{n\ge m}\{u\in K : |D_n(u)| > 2c\}$ is dense in $K$: any omitted open ball would support a nonnegative bump $\varphi\in C_c^\infty(\mathrm{int}\,K)$ contradicting Eq.~\eqref{eq:distlim}. By the Baire category theorem, $\bigcap_{m\ge 1} U_m$ is nonempty; pick one $u_* \in K$ with $|D_n(u_*)| > 2c$ infinitely often. Passing to a subsequence on which one fixed orientation $\varepsilon\in\{+1,-1\}$ realizes at least half of $|D_n(u_*)|$ yields, after replacing $(e,f_*)$ by $(\varepsilon e,\varepsilon f_*)$ (which preserves $w(\phi)$, $H(\phi)$, and $L_n(\phi)$),
\begin{equation}
\label{eq:Jstar_lb}
\frac{|J_n(\phi_*)|}{N_n} \ge c\,\frac{s_n}{R_n}.
\end{equation}

\emph{Step 3: Perturbing away from the zero.} For each fixed $n$, Cauchy--Schwarz and spatial homogeneity give
\begin{align}
&|J_n(\phi)-J_n(\phi_*)|\nonumber\\
&\quad\le \|Y_{s_n}(0,e)Y_{t_n}(R_nu_*,f_0)^q\|_2\nonumber\\
&\qquad{}\times S_2\bigl(s_n|f(\phi)-f(\phi_*)|\bigr)^{1/2}.
\label{eq:cs_perturb}
\end{align}
The $L^2$ norm is finite at every $n$ by the fixed-order moment bounds, and $S_2(r)\to 0$ as $r\downarrow 0$. Since $H'(\phi_*)\ne 0$ by Eq.~\eqref{eq:Hprime}, $H$ is strictly monotone on a neighborhood of $\phi_*$. For each $n$ choose $\phi_n = \phi_* + \delta_n$ in that neighborhood with $0 < |\delta_n| \le s_n^2 / n$ small enough that the right-hand side of Eq.~\eqref{eq:cs_perturb} is at most $\frac{c}{2} N_n s_n / R_n$. Then $0 < |H(\phi_n)| = O(|\delta_n|) = o(s_n^2)$, and Eq.~\eqref{eq:Jstar_lb} yields Eq.~\eqref{eq:Jn_lb}.

\emph{Step 4: Asymptotics of the exact local covariance.} In our dimensionless units, Ref.~\cite[Eq.~(B15)]{Wen2026W} gives the exact radial integral
\begin{align}
S_2(r) &= 2\int_0^r \frac{\int_0^v y^2 C_{\mathrm{rad}}(y)\,dy}{v^{2+\xi}}\,dv \nonumber\\
&= \frac{2 r^g}{3g} + \frac{C_{\mathrm{rad}}''(0)}{5(g+2)} r^{g+2} + O(r^{g+4}). \label{eq:S2exp}
\end{align}
Because $C$ is radial, smooth, rapidly decreasing, positive definite, and normalized by $C(0)=1$, $-C_{\mathrm{rad}}''(0) = \int k_1^2 \widehat{C}(k)\,d^3k/(2\pi)^3 > 0$ is a strictly positive directional spectral second moment. Setting $w_n = w(\phi_n)$, polarization gives $L_n(\phi_n) = S_2(s_n) - \frac{1}{2} S_2(w_n s_n)$, so Eq.~\eqref{eq:S2exp} expands uniformly (as $w_n\to w_*$) to
\begin{align}
L_n(\phi_n)&=\frac{2}{3g}s_n^g H(\phi_n)+O(s_n^{g+4})\nonumber\\
 &\quad +\frac{C_{\rm rad}''(0)}{5(g+2)}s_n^{g+2}\bigl(1-\tfrac12 w_n^{g+2}\bigr).\label{eq:Lnexp}
\end{align}
Since $H(\phi_n) = o(s_n^2)$, the first term is $o(s_n^{g+2})$. Meanwhile $w_*^g = 2$ implies $1 - \frac{1}{2} w_n^{g+2} \to 1 - w_*^2 < 0$, proving the second assertion in Eq.~\eqref{eq:H_L_nonzero}. Discard finitely many indices to keep $L_n$ positive throughout.

Finally, dividing by $N_n$, $|J_n^{\mathrm{lead}}(\phi_n)|/N_n = O(|H(\phi_n)|) = o(s_n^2)$ while $|J_n^{\mathrm{loc}}(\phi_n)|/N_n \asymp |L_n(\phi_n)|/s_n^g \asymp s_n^2$. Comparing with Eq.~\eqref{eq:Jn_lb} shows that both ratios diverge at least as fast as $(s_n/R_n)/s_n^2 = (s_n R_n)^{-1}$.
\end{proof}

The three short chords have different midpoints. Their leading local contributions cancel at $\phi_*$, yet translating them against the outer correlation leaves the derivative in Eq.~\eqref{eq:distlim}. At one fixed separation direction this yields the subsequence lower bound~\eqref{eq:Jstar_lb}. The perturbation preserves half that bound while reducing the leading local term below the order of the forcing correction.

\subsection{The source in the fourth cumulant equation}
\label{sec:cumulant}

A related structural feature appears in the exact PDE for multipoint correlators $F_n(x_1,\dots,x_n) = \E\prod_{i=1}^n \theta(x_i)$. On translation-invariant functions, the backward generator after mass removal is
\begin{equation}
\label{eq:genLn}
\cL_n=\kappa\sum_i\Delta_i-\sum_{i<j}\dd_{ij}:\partial_i\partial_j.
\qquad \dd_{ij} = \dd(x_i - x_j).
\end{equation}
Here $\dd_{ij}=\dd(x_i-x_j)$. Splitting an infinitesimal backward age pairs one forcing injection with the remaining $n-2$ slots, giving the stationary balance $-\cL_n F_n=\sum_{i<j} C(x_i-x_j)F_{n-2}^{\widehat{ij}}$~\cite[Eq.~(6)]{Fairhall1997}, where the hat deletes $i,j$. In the final limit use $\kappa=0$ off the diagonals.

At fourth order, write $U_{ij} = F_2(x_i,x_j)$ and decompose $F_4 = F_4^c + \sum_{ij|kl} U_{ij} U_{kl}$ over the three pairings $\{12|34, 13|24, 14|23\}$. Because $\cL_4$ acting on a function of $(x_i,x_j)$ alone reduces to $\cL_2^{(ij)}$ with $-\cL_2^{(ij)} U_{ij} = C(x_i-x_j)$, the forcing terms cancel against the individual generator terms, leaving the exact forced cumulant equation (SM, Sec.~7, Eq.~(29))
\begin{equation}
\label{eq:cumulant4}
\begin{aligned}
-\cL_4F_4^c&=\sum_{ij|kl}\bigl[\cL_4(U_{ij}U_{kl})-U_{ij}\cL_4 U_{kl}\\
&\hspace{5em}{}-U_{kl}\cL_4 U_{ij}\bigr].
\end{aligned}
\end{equation}
Each summand pairs the two gradients with the velocity double difference between pairs ($\nabla U_{ij}=\nabla_i U_{ij}$):
\begin{equation}
\label{eq:crosssource}
-(\dd_{ik} - \dd_{il} - \dd_{jk} + \dd_{jl}) : (\nabla U_{ij}\otimes\nabla U_{kl}).
\end{equation}
Evaluate Eq.~\eqref{eq:crosssource} in the two-pair off-diagonal limit $|x_3-x_1|\asymp |x_4-x_2|\asymp r \to 0$ at fixed small $R = |x_1-x_2| > 0$. The short-short pairing $13|24$ gives $O_R(r^{2g})$, since the double difference of $\dd$ is $O_R(r^2)$ and $|\nabla U| \asymp r^{g-1}$. By contrast, each of the two long oriented pairings $12|34$ and $14|23$ converges to $2\,\dd(x_1-x_2):(\nabla U)^{\otimes 2} > 0$, because $\nabla U$ is odd while the double difference flips sign between $12|34$ and $14|23$.

This nonvanishing cross source---which coincides with the inhomogeneous source identified in Ref.~\cite[Eqs.~(2.5)--(2.6b)]{Chertkov1995}---rules out the homogeneous fourth-cumulant equation of Ref.~\cite[Eq.~(19)]{LvovProcaccia1996} as an exact identity. Equation~\eqref{eq:statcons} conserves the leading zero-marginal projection. Furthermore, in the binary-operator analysis of Ref.~\cite[Eqs.~(20)--(22)]{LvovProcaccia1996}, the velocity double difference between two short chords is $O(st R^{\xi-2})$, while our pre-contact decoupling (Sec.~\ref{sec:decoupling}) additionally controls correlations with the moving group centers. Taking all four differences eliminates every term missing a vertex, and disconnected two-pair products scale as $r^{2g} \ll r^{z_4}$ on a fixed local shape, so Eq.~\eqref{eq:single_asymp} assigns the identical leading four-slot functional $H_4$ to the connected difference directly in the inertial limit, without assuming a viscous matching scale for gradients. Ref.~\cite[Sec.~III]{Chertkov1995} computes the outer anomaly at large spatial dimension and Ref.~\cite[Eqs.~(4.25)--(4.26), Sec.~V and Appendix~D]{Arad2000} analyzes anisotropic sectors perturbatively to first order in $\xi$. Theorems~\ref{thm:twosite}--\ref{thm:tree} hold nonperturbatively in three dimensions for all $0<\xi<2$.

\section{Proof of the moment laws}
\label{sec:proofs}

The estimate before contact must remain valid when tracers nearly coincide within a group, and its errors must sum over arbitrarily many octaves. Positivity requires a separate argument after this comparison.

\subsection{Pre-contact decoupling without an internal cutoff}
\label{sec:decoupling}

Place finitely many centers at minimum mutual distance $D$, each carrying an anchor, with additional tracers at offsets $r u_i$ around their respective centers. Observe all anchor differences relative to the first anchor and all extra positions relative to their own moving anchors. In SM, Sec.~2, Eq.~(3), we prove that over age $\tau r^g$ ($\tau$ in a fixed compact subset of $(0,\infty)$), the joint transition law differs in total variation from the factorized product
\begin{equation}
\label{eq:factor_law}
P_{\tau r^g}^{\mathrm{anchors}} \otimes \bigotimes_i P_{\tau r^g}^{[j_i]}
\end{equation}
by at most $C (r/D)^\beta (1 + \max |u_i|)^B$ for constants $\beta>0$, $B<\infty$. Equation~\eqref{eq:factor_law} uses the \emph{exact} joint anchor transition rather than frozen centers, requires no bound on the ratio of largest to smallest anchor distances, and survives multiplication by arbitrary fixed polynomial weights in final internal coordinates (in $r$-units) and normalized anchor displacements (divided by $r^{g/2}(d_0+r)^{\xi/2}$) with adjusted $\beta,B$, by Eq.~\eqref{eq:exptrans} and Cauchy--Schwarz.

The covariance matrix can degenerate within a group. Hakulinen~\cite[Theorem~4.9, Corollaries~4.21--4.22]{Haku} gives a local block comparison and heat bounds. We need a relative error that vanishes uniformly over the internal geometries.

\emph{1. Covariance in tree coordinates (SM, Sec.~2.1).} On any finite configuration of distinct points, construct a Euclidean minimum spanning tree (MST) and normalize each directed edge's velocity difference by $|e|^{\xi/2}$. For two edges of lengths $a\le b$, global H\"older continuity of $\dd$ ($\xi\le 1$) or of $\nabla\dd$ ($\xi>1$) bounds the normalized cross block by $C(a/b)^\nu$ with $\nu = \min(\xi,g)/2$; at separation $D\ge 4b$, the second derivative improves this to $C(ab)^{g/2} D^{-g}$. To obtain a uniform \emph{lower} Gram bound with no collision cutoff, pass to subsequences grouping edges into comparability classes: disparate scales decouple, and within each class contracting smaller edges leaves distinct limit vertices by the MST exchange property, forming limiting trees whose Gram matrices are positive definite because testing the transverse Fourier form with curls of local cutoff linear potentials detects every nonzero vector charge, and leaf peeling gives independent edge charges.

Scaling $r=1$ and $H=D/r$, normalize initial anchor MST edges by $d_e^{\xi/2}$ and keep internal offsets in physical units. Inside a coordinate box of radius $O(H^\delta)$ (small $\delta>0$), the anchor covariance differs by $O(H^{-c})$ from its initial uniformly elliptic matrix, while the internal MST cross blocks with anchor edges and other internal trees decay as negative powers of $H$. By congruence, the uniform lower Gram bound implies that the full generator matrix differs from the block matrix (frozen anchor covariance plus exact internal matrices) by $O(H^{-c})$ in \emph{relative} quadratic form, controlling even nearly collinear internal configurations.

\emph{2. From relative forms to point-start variation (SM, Sec.~2.2, Eq.~(4)).} Kill both processes upon exiting the $O(H^\delta)$ box; unrestricted exit probabilities are $O_k(H^{-k\delta})$ for every $k$ by the maximal bound after Eq.~\eqref{eq:exptrans}. The unrestricted frozen product obeys a $1\to\infty$ ultracontractive bound $C t^{-Q}$ with $Q = \frac{3}{2}(\#\mathrm{anchors}-1) + \frac{3}{g}\sum j_i$ from the Gaussian kernel and Ref.~\cite[Eq.~(B20)]{Wen2026W}. Form comparison transfers the $1\to 2$ bound $C t^{-Q/2}$ to the exact killed semigroup $U_t$ and gives $\|U_t - V_t\|_{2\to 2} \le C H^{-c}$, whence replacing $U_{\tau-v}$ by $V_{\tau-v}$ in $U_v U_{\tau-v}$ costs at most $C v^{-Q/2} H^{-c + \delta m/2}$ in total variation (SM, Eq.~(4), with total dimension $m$). The short initial piece of duration $v = H^{-\lambda}$ is bridged against the unrestricted frozen product using its starting-point variation modulus $C(1+M)^B |h|^\alpha$, obtained for internal slots from the common-row $L^2$ identity
\begin{equation}
\label{eq:rowL2}
\E\bigl\|\cK_t(x) - \cK_t(y)\bigr\|_2^2 = 2\bigl[p_t^0(0) - p_t^0(x-y)\bigr],
\end{equation}
with $p_t^0(z) = c_t e^{-|z|^g/(g^2 t)}$~\cite[Supplement~Sec.~2.2, Eqs.~(6)--(6a), pp.~17--18]{Wen2026S}. Choosing $\lambda Q/2 < c/2$ and then $\delta$ sufficiently small yields the bound for Eq.~\eqref{eq:factor_law}; weak continuity and lower semicontinuity of variation extend it to coincident starts.

\subsection{Global tree upper bound and moving anchors}
\label{sec:treeub}

To prevent octave errors from accumulating and to control all overlapping and contact configurations simultaneously, we prove a global tree upper bound (SM, Sec.~3). Call a \emph{leaf} the square $Y_i^2$ of an increment based at $x_i$ of length at most an assigned radius $0<a_i \le 1$ (or a squared point value with $a_i = 1$). At scale $u\in(0,1)$, retain active leaves with $a_i\le u$, join kept bases at distance at most $u$, and let $B$ range over the resulting connected components. Define
\begin{equation}
\label{eq:treeweight}
Z(u) = \sum_B z_{2|B|},
\qquad
W = \exp\Bigl(-\int_0^1 Z(u)\,\frac{du}{u}\Bigr).
\end{equation}
For at most $N/2$ leaves we establish
\begin{equation}
\label{eq:globalub}
\E\prod_i Y_i^2 \le C_N W
\end{equation}
(SM, Sec.~3.1, Eqs.~(5)--(6)), which immediately yields the contact bound~\eqref{eq:twosite_ub} by placing $p/2$ and $q/2$ leaves at $x$ and $y$ with radii $s$ and $t$ (SM, Sec.~3.4, Eq.~(11)).

The proof defines the finite floor supremum $B_h \ge 1$ of $\E\prod_i Y_i^2/W$, including the empty product, over assigned radii $a_i \ge h > 0$ and rules out $B_h \to \infty$ by induction on the number of comparability classes in the finite scale list $\{a_i, 1, \min(1,\max(a_i,a_j,|x_i-x_j|))\}$ (SM, Eq.~(7)). Writing $s$ for the largest entry of the smallest class and $D\gg s$ for the smallest entry of the next, active leaves have $a_i\asymp s$ in components of diameter $O_N(s)$ separated by at least $D$, while passive leaves have $a_i\ge D$. Placing an anchor in each active component and extending to a $D$-separated net, let $W_r$ be the weight obtained by placing active bases at their anchors and raising active radii to $r\in[s,D)$, so that $W_r \asymp W(r/s)^{Z_*}$ with $j_i$ active factors in component $i$ and $Z_* = \sum_i z_{j_i}$ (SM, Eq.~(8)).

We telescope over dyadic steps $r = s, 2s, \dots$ up to $l\in(\varepsilon D/2, \varepsilon D]$ between \emph{ideal steps}---which evolve anchors jointly, evolve active internal lists independently, carry passive offsets rigidly on their anchors, and omit forcing---and true steps, denoting by $I_r$ the expectation after ideal steps to $r$. Recentering each active slot at its moving anchor eliminates omitted terms by zero marginals. Each dyadic step incurs three defects, all summable in $r/D$ (SM, Sec.~3.2, Eq.~(9)):
\begin{equation}
\label{eq:telescope}
|I_r - I_{2r}| \le C B_h W (r/D)^\epsilon.
\end{equation}
First, forcing over a true step of duration $(2^g-1)r^g$ has conditional Gaussian standard deviation bounded in $L^k$ by $C_k r^{g/2} a$ up to polynomial offset weights (with $a=r$ active, $a=a_i$ passive, $a=1$ single point; SM, Eq.~(10)) because $2(1-C(z)) \le C'|z|^2$; deleting the replaced old factor costs at most $a^{-g/2}$, leaving a gain $(r/D)^{g/2}$ even at order two. Second, replacing transported passive endpoints by rigid offsets introduces an error increment of length at most $K a_i(r/a_i)^{g/2}$; shrinking its leaf radius inside $W$ gains a factor $(r/D)^{g d_N/4}$ with $d_N = z_N - z_{N-2} > 0$ by concavity and a square-root bound on the altered factor. A new bridge between two neighbors can merge them at most a factor of two earlier than their direct edge. Third, replacing the active step by Eq.~\eqref{eq:factor_law} costs a power of $r/D$ on anchor separations $\ge D/2$, while early anchor approaches below $D/2$ cost $O_A((r/D)^A)$ for every $A$.

Controlling the weight change under anchor motion requires care near the unit cap ($R\ge 1$) and for unbounded outer aspect ratios. After promoting active radii to $r$ and before shrinking any passive leaf, let $a = \max(a_i,a_j,r)$ for two bases, let $\mathbf{D}_0, \mathbf{D}_1$ be the raw separation vectors of their anchors at the start and end of the move ($D_0 = |\mathbf{D}_0|$), and let $b, b'$ be the old and new capped effective distances. Old offsets are $O(a)$, new offsets are $O(Ka)$, and $|\mathbf{D}_1 - \mathbf{D}_0| \le K r^{g/2} D_0^{\xi/2}$ for a random variable $K\ge 1$ whose fixed moments grow at most polynomially in the current internal offsets. Since $b'\ge a$ and $b\lesssim\min(1,D_0+a)$, a three-way split bounds $b/b'$ uniformly for every fixed constant $C$ sufficiently large relative to the offset constants:
\begin{itemize}
\item If $D_0 \le CKa$, then $b\lesssim Ka$ and $b/b'\lesssim K$ (covering shared anchors).
\item If $D_0 > CKa$ and $|\mathbf{D}_1-\mathbf{D}_0| < D_0/2$, then the new raw base distance is at least $D_0/2 - O(Ka) \ge D_0/4$, so $b' \ge \min(1,D_0/4) \gtrsim b$.
\item Otherwise $\frac{1}{2} D_0 \le K r^{g/2} D_0^{\xi/2}$, which gives $D_0 \le (2K)^{2/g} r$ because $1-\xi/2 = g/2$; hence $b \lesssim K^{2/g} a$ and $b/b' \lesssim K^{2/g}$.
\end{itemize}
Thus every distance ratio is controlled by a fixed power of $K$ regardless of whether $R\ge 1$ or the outer aspect ratio diverges. At the terminal scale $l\asymp\varepsilon D$, truncating offsets and normalized anchor displacements at a large constant $K_0$ preserves scale comparability in the induction: for $D\to 0$, an old capped distance $b = O(D)$ satisfies $D_0 = O(D)$ and displacement $O(KD)$ (since $g+\xi = 2$), while the retained radius floor (and cap if $D\asymp1$) keeps $b'\gtrsim D$; for $b\gg D$, either $b\asymp 1$ (cap) or $b\to 0$, in which case $D_0 = O(b)$ and the displacement is $O(K D^{g/2} b^{\xi/2}) = o(b)$ for bounded $K$, giving $b'\lesssim Kb$. Hence the first scale class disappears without creating any new class, allowing induction to drive $I_l/(B_h W)\to 0$ as $K_0\to\infty$ and then $\varepsilon\downarrow 0$, completing Eq.~\eqref{eq:globalub} (SM, Sec.~3.3).

For the single-scale merger~\eqref{eq:singlescale}, comparable inner scales telescope directly to $l = R\lambda$ using Eq.~\eqref{eq:proj}, yielding Eq.~\eqref{eq:Bdef} as a Cauchy limit with error $O(\lambda^\epsilon)$. Disparate inner scales induct on comparability classes: telescoping only the smallest class up to $l = R\lambda b$ (where $a$ is the largest radius in the first class and $b$ the smallest in the next, in outer units) leaves each active local functional invariant under the exact semigroup scaling (SM, Sec.~4.2, Eq.~(17))
\begin{equation}
\label{eq:exact_int}
\begin{aligned}
&H_{j_i}\!\left(T_{l/(Ra)}^{[j_i]} D_{a_i/a}\bigotimes_{\nu=1}^{j_i} f_{i\nu}\right)\\
&\qquad=(Ra_i/l)^{z_{j_i}}H_{j_i}(f_{i1},\ldots,f_{ij_i}),
\end{aligned}
\end{equation}
which cancels the normalizer shift on short branches without assuming any ratio bound.

\subsection{Strict positivity via rearrangements and weighted renewal}
\label{sec:positivity}

Proving $B > 0$ in Eq.~\eqref{eq:Bpos} requires two separate ingredients (SM, Sec.~5).

\emph{1. Mixed strictness of $H_N$ (SM, Sec.~5.1, Eq.~(18)).} For any nonzero real zero-mass inputs $v_1,\dots,v_b$ with all polynomial absolute moments and positive even multiplicities $k_1,\dots,k_b$ summing to $N$,
\begin{equation}
\label{eq:mixed_strict}
H_N\bigl(v_1^{[k_1]},\dots,v_b^{[k_b]}\bigr) > 0.
\end{equation}
Nonnegativity follows from Eq.~\eqref{eq:single_asymp}. For $L^2$ densities, if Eq.~\eqref{eq:mixed_strict} vanished, statistical conservation~\eqref{eq:statcons} would force the mixed observation to vanish almost surely after any positive common age $t>0$. Approximating the relative velocity on Fourier annuli $j^{-1} < |k| < j$~\cite[Eqs.~(P5)--(P9)]{Wen2026W} and applying a deterministic solenoidal drift $t^{-1} u_{s/t}$ vanishing at the origin via a Gaussian shift (whose squared norm is bounded uniformly in $j$) at fixed $t$, followed by $t\downarrow0$, transfers nullity to every smooth volume-preserving diffeomorphism $\phi$ generated away from the origin. Thus the continuous kernel $h$ of $H_N$ annihilates $U_\phi f$ for $f = \Sym\bigotimes_i v_i^{\otimes k_i} \ne 0$. Localizing to disjoint balls away from zero where $f$ has nonzero mean-zero projection and invoking the scalar-commutant irreducibility of local volume-preserving actions~\cite[Supplement~S2.1, pp.~10--11, Eqs.~(P2)--(P3)]{Wen2026W} forces all mixed first derivatives of $h$ to vanish off coincidences, contradicting the normalization $H_N((\delta_e-\delta_0)^{\otimes N}) = 1$. General inputs reduce to $L^2$ densities after a short common heat time via Eq.~\eqref{eq:rowL2}.

\emph{2. Simultaneous retention up to a fraction of the gap (SM, Secs.~5.2--5.3, Eqs.~(19)--(23)).} Work in outer units at distinct centers with unit inputs $d_i=\delta_{e_i}-\delta_0$ scaled to length $a$ and fixed small stopping scale $l = 2^k a$ ($k\to\infty$). Let $M_r$ be the joint signed law of the transported active dipole powers at age $r^g-a^g$, rescaled by $r$ relative to their anchors. Equip internal slots with the exponentially weighted variation norm $w(u) = \exp(\alpha\sum |u_b|^g)$ ($\alpha>0$ small). By Ref.~\cite[Eq.~(B23)]{Wen2026W} and Eq.~\eqref{eq:proj}, the independent product flow over ratio $b\ge 1$ has $w$-norm at most $C b^{-Z}$ on tensors symmetric within groups and zero-marginal in each slot. On a single dyadic step, Eq.~\eqref{eq:exptrans} provides a strict exponential margin ($\alpha' > \alpha$) that absorbs all polynomial weights in Eq.~\eqref{eq:factor_law}, giving a one-step $w$-operator error $C r^\beta$ on well-separated anchors. Calling a step \emph{good} when every relative anchor vector moves by at most $r^{g/4}$ (so good histories keep anchor distances in compact positive intervals for small $l$), telescoping the normalized all-good norm $b_r = (r/a)^Z \|M_r^{\mathrm{good}}\|_w$ yields the closed renewal inequality (SM, Eq.~(20))
\begin{equation}
\label{eq:renewal}
b_l \le C + C \sum_{\substack{a\le r < l \\ r/a\ \mathrm{dyadic}}} r^\beta b_r,
\end{equation}
which bounds $\sup b_r \le 2C$ for small $l$, while any first failed step costs $O_A(r^A)$ and needs no post-contact cancellation thereafter. Consequently, $(l/a)^Z \|M_l - \mathcal{L}(A)\otimes\bigotimes_i (T_{l/a}^{[j_i]} d_i^{\otimes j_i})\|_w \le C l^\beta$ (SM, Eq.~(19)).

Writing $\eta_i$ for the rescaled signed outputs at $l$, the square-cone lemma~\cite[Supplement~S1.3]{Wen2026W} furnishes wavevectors $k_i$ such that the translation-invariant Fourier tilt $F = \prod_i |\widehat{\eta}_i(k_i)|^{j_i}$ satisfies $(l/a)^Z \E F \ge c > 0$ (SM, Eq.~(21)). Meanwhile, applying Eq.~\eqref{eq:renewal} at $l/2$ and interpolating the weighted $L^1$ bound~\eqref{eq:exptrans} against the uniform fresh-row $L^4$ density bound of Ref.~\cite[Supplement~Sec.~3.2, p.~20]{Wen2026S} via $\|e^{c_1|\cdot|^g} f\|_2 \le \|e^{3c_1|\cdot|^g} f\|_1^{1/3} \|f\|_4^{2/3}$ controls the exponentially weighted $L^2$ norms $L_i = \|\eta_i e^{c_1|\cdot|^g}\|_2$ under the tilt: $(l/a)^Z \E\prod_i L_i^{j_i} \le C$ (SM, Eq.~(22)). Under the probability tilted by $F/\E F$, on an event of probability at least $1/2$, every normalized active output $\eta_i / |\widehat{\eta}_i(k_i)|$ lies in a weakly compact weighted-$L^2$ family bounded away from zero, while every outer dipole endpoint row keeps at least $9/10$ of its mass inside a small closed ball around its start, disjoint from the ball at the other end of the same dipole. These rows also have uniform polynomial moment bounds. On this compact product set, Eq.~\eqref{eq:mixed_strict} has a strictly positive minimum. Statistical conservation~\eqref{eq:statcons} then bounds the initial $H_N$ below by $c_l(a/l)^Z$, and letting $a = 2^{-k} l \to 0$ in the $H_N$ version of Eq.~\eqref{eq:singlescale} proves $B > 0$ in Eq.~\eqref{eq:Bpos}. Finally, compactness across subsequences of $s/t$ and $R/t$ combines Theorem~\ref{thm:singlescale}, Proposition~\ref{prop:single}, and Eq.~\eqref{eq:mixed_strict} to yield the uniform contact lower bound~\eqref{eq:twosite_lb} (SM, Sec.~6.1).

\section{Spatial Sampling and the Sharp \texorpdfstring{$L^k$}{Lk} Measure Limit}
\label{sec:sampling}

Do two observers, one integrating throughout a fixed volume and one taking a single direction at each grid point, recover the same random measure? Rubtsov~\cite[Theorems~2.1--2.4, 13.2]{RubM} treated the decaying scalar on a torus, in all dimensions $d\ge2$. For $D_p=d+p\zeta'_p-\zeta_p>0$ he obtained an $L^1$ continuum limit for angular averages and other local tests. The measure has finite or infinite moments of order $q>1$ according as $\tau_p(q)=d(q-1)+\zeta_{pq}-q\zeta_p$ is positive or negative. He also obtained a spatially averaged small-ball law and the dimension $D_p$ of the corresponding mean-oscillation level set for a nonconstant field.

For the stationary forced field we obtain a common continuum and mesh limit with arbitrary prescribed directions. Our integer-moment criterion includes divergence of the approximating moments at equality. We keep the window fixed, in contrast to mixed asymptotics with concatenated cascade samples~\cite{Muzy2008,Bacry2010}.

For fixed distinct points $x\ne y$, applying the single-scale telescoping of Sec.~\ref{sec:treeub} in physical coordinates up to a small scale $\lambda \ll \min(1,|x-y|)$ and evaluating against the continuous stationary $(p+q)$-point moment yields (SM, Sec.~8.1, Eq.~(30))
\begin{equation}
\label{eq:Gpq}
s^{-z_p} t^{-z_q} \E\bigl[X_s(x,e)^p X_t(y,f)^q\bigr] \longrightarrow G_{pq}(y-x)
\end{equation}
locally uniformly off the diagonal $x=y$, independent of the unit directions $e,f$ and of the ratio $s/t$. Taking the inner limit first in Theorem~\ref{thm:twosite} fixes its short-distance singularity,
\begin{equation}
\label{eq:Gpq_sing}
G_{pq}(z) \sim K_{p+q} B_{p,q}(\xi)\, |z|^{-\alpha_{pq}} \quad (z\to 0),
\end{equation}
while Eq.~\eqref{eq:twosite_ub} gives the global bound $G_{pq}(z) \le C(1 + |z|^{-\alpha_{pq}})$.

Consider a deterministic continuous compactly supported test function $\phi \in C_c(\R^3)$. Define both the continuum integral with any prescribed deterministic measurable direction field $e(x)\in S^2$,
\begin{equation}
\label{eq:Zcont}
Z_{s,p}(\phi) = \int_{\R^3} \phi(x)\, s^{-z_p} X_s\bigl(x,e(x)\bigr)^p\,dx,
\end{equation}
and the cubic Riemann sum over a mesh $\Lambda_s = x_0 + s\mathbb{Z}^3$ of arbitrary origin $x_0$ and arbitrary deterministic per-cell unit directions $e_x\in S^2$,
\begin{equation}
\label{eq:Zmesh}
Z_{s,p}^{\mathrm{mesh}}(\phi) = s^3 \sum_{x\in\Lambda_s} \phi(x)\, s^{-z_p} X_s(x,e_x)^p.
\end{equation}
For each positive even $p$ and integer $k\ge 2$, define the $k$-th fusion index
\begin{equation}
\label{eq:ckp}
c_k(p) = \frac{k z_p - z_{kp}}{k - 1},
\end{equation}
so that $c_2(p) = \alpha_p = 2z_p - z_{2p}$. By strict concavity of $m\mapsto z_m$ and $z_{kp} > z_p$, the sequence $k\mapsto c_k(p)$ is strictly increasing and obeys $0 < c_k(p) < z_p$ for every $k\ge 2$.

\begin{theorem}[Common power measure]
\label{thm:sampling}
Fix a positive even integer $p\in 2\N$ and an integer $k\ge 2$.
\begin{enumerate}
\item The continuum integrals $Z_{s,p}(\phi)$ and cubic mesh sums $Z_{s,p}^{\mathrm{mesh}}(\phi)$ converge in $L^k$ as $s\downarrow 0$ on every real $\phi\in C_c(\R^3)$ to a common locally finite random measure $\nu_p$ (with mean $\E[\nu_p(dx)] = K_p\,dx$) if and only if
\begin{equation}
\label{eq:Lk_crit}
c_k(p)<3\quad\Longleftrightarrow\quad kz_p-z_{kp}<3(k-1).
\end{equation}
In particular, $z_p \le 3$ suffices for convergence in $L^k$ at every integer $k\ge 2$.
\item Whenever $c_k(p) < 3$, the $k$-th moment of the measure of a small ball $B_\rho$ obeys
\begin{equation}
\label{eq:ball_k}
\E\bigl[\nu_p(B_\rho)^k\bigr] \sim C_{k,p}\, \rho^{3k + z_{kp} - k z_p}
\qquad (\rho\downarrow 0),
\end{equation}
with strictly positive finite constant
\begin{equation}
\label{eq:Ckp}
C_{k,p} = K_{kp} \int_{B_1^k} B\bigl(\{x_i,p\}_{i=1}^k\bigr)\,dx_1\cdots dx_k.
\end{equation}
For $\alpha_p,\alpha_q<3$ the joint second moment measure is $G_{pq}(y-x)\,dx\,dy$. For $\alpha_p<3$, $\E[\nu_p(B_\rho)^2]\asymp \rho^{6-\alpha_p}$, and $\nu_p$ has finite $a$-energy on bounded sets almost surely for every $0 < a < 3-\alpha_p$; consequently every set of Hausdorff dimension strictly less than $3-\alpha_p$ carries zero $\nu_p$ mass (this holds at every fixed even $p$ whenever $M\le 3$).
\item If $c_k(p) \ge 3$, then the $k$-th moments of $Z_{s,p}(\phi)$ and $Z_{s,p}^{\mathrm{mesh}}(\phi)$ diverge as $s\downarrow 0$ on every nonzero nonnegative $\phi\in C_c(\R^3)$.
\end{enumerate}
\end{theorem}

The full proof occupies SM, Secs.~8.1 and~8.3, Eqs.~(30)--(32) and~(34)--(35); we highlight the two core steps establishing the sharp threshold for arbitrary integer $k\ge 2$, including odd $k$.

For sufficiency when $c_k(p) < 3$, lifting any cubic mesh sum at scale $s_i$ to an integral over cell points $x_i$ lets us dominate the normalized global tree weight $W$ of Eq.~\eqref{eq:treeweight} (with $p/2$ identical leaves per site) uniformly in all scales $s_i$ and sampling schemes. At threshold level $u$, each nonsingleton active component $B$ contributes a net exponent gain $|B|z_p - z_{p|B|} = (|B|-1)c_{|B|}(p) \le (|B|-1)c_k(p)$ by monotonicity of $c_m(p)$; singletons contribute zero. The total gain $\sum_B(|B|z_p - z_{p|B|})$ is therefore bounded by $c_k(p)$ times the rank (number of forest edges) of the active threshold graph. Because two active cells of size at most $u$ with representatives within $u$ have actual point distance at most $Cu$, this rank is bounded by the number of edges of length at most $Cu$ in a Euclidean MST on $(x_1,\dots,x_k)$ (Kruskal's construction~\cite[p.~48]{Kruskal}). Integrating over $u\in(0,1)$ yields a scale-independent integrable majorant summed over finitely many labeled trees $\cT$ (SM, Eq.~(35)):
\begin{equation}
\label{eq:mst_maj}
\sum_{\cT}\prod_{ij\in\cT} \bigl(1\wedge |x_i-x_j|\bigr)^{-c_k(p)}.
\end{equation}
Integrating leaves sequentially shows that Eq.~\eqref{eq:mst_maj} is integrable on bounded windows precisely when $c_k(p) < 3$. Dominated convergence combined with the $k$-center version of Eq.~\eqref{eq:Gpq} then gives the identical limiting integral for every mixed $k$-fold product of continuum or mesh observations on a nonnegative $\phi\in C_c(\R^3)$. For any two such observations $U,V$ (possibly at different scales, directions, or discretizations),
\begin{equation}
\label{eq:odd_k}
\E\bigl[|U-V|^k\bigr] \le \E\bigl[(U-V)^2 (U+V)^{k-2}\bigr] \longrightarrow 0,
\end{equation}
because every degree-$k$ monomial on the right converges to the same limit and the sum of its coefficients vanishes at $(1,1)$. This proves joint $L^k$ Cauchy convergence for odd as well as even $k$, and splitting signed $\phi = \phi_+ - \phi_-$ completes the convergence. Approximating $\ind_{B_\rho}$ from above and below with Eq.~\eqref{eq:mst_maj} controlling boundary strips, rescaling, and applying Eqs.~\eqref{eq:singlescale} and~\eqref{eq:Bpos} yields Eqs.~\eqref{eq:ball_k}--\eqref{eq:Ckp}.

For necessity when $c_k(p) \ge 3$, fix a patch where $\phi\ge c > 0$, place one center in its interior, and place the other $k-1$ centers in mutually separated subpatches across disjoint dyadic shells of radius $\rho$. Applying the distinct-site limit followed by Theorem~\ref{thm:singlescale} and Fatou's lemma produces a lower bound of order $\rho^{3(k-1) + z_{kp} - k z_p} = \rho^{(k-1)(3-c_k(p))}$ per shell, forcing divergence even at $c_k(p)=3$, where each limiting shell contributes at least a fixed positive amount. In particular, for the empirical mesh average $A_p = n^{-1}\sum X_s^p$ ($n\asymp s^{-3}$) on a quasiuniform window, Eq.~\eqref{eq:twosite_ub} and dyadic shell counting give (SM, Sec.~3.4, Eq.~(12))
\begin{equation}
\label{eq:Ap2}
\E[A_p^2] \le C s^{2z_p}
\begin{cases}
1, & \alpha_p < 3, \\
1 + \log(1/s), & \alpha_p = 3, \\
s^{3-\alpha_p}, & \alpha_p > 3,
\end{cases}
\end{equation}
matched in order on regular meshes by Eq.~\eqref{eq:twosite_lb}. Averaging independent windows divides the variance by the number of windows. Thus the three cases give sufficient sample sizes for vanishing relative variance, without assuming spatial independence within a window.

\subsection{Mesh exceedance counts of fixed jumps}
\label{sec:exceed}

When $M < \infty$ ($1<\xi<2$), the two-site contact bound~\eqref{eq:twosite_ub} and shell counting~\eqref{eq:Ap2} also control the spatial count $N_s$ of fixed-threshold exceedances $\{X_s > h\}$ on a regular mesh of spacing $s$ in a unit-size window (SM, Sec.~8.2, Eq.~(33)). From Ref.~\cite[Secs.~F1--F4]{Wen2026S}, $\E[N_s] = s^{M-3+o(1)}$. Applying Markov's inequality at successively larger fixed even orders in Eqs.~\eqref{eq:twosite_ub} and~\eqref{eq:Ap2} yields
\begin{equation}
\label{eq:Ns}
\begin{gathered}
\E[N_s^2]\le s^{\min(2M-6,M-3)+o(1)},\\
\Prob(N_s>0)=s^{(M-3)_++o(1)},
\end{gathered}
\end{equation}
by the Cauchy--Schwarz lower bound and union upper bound, whence the conditional cluster count obeys $\E[N_s \mid N_s > 0] = s^{-(3-M)_+ + o(1)}$. The same bounds hold for the ball volume marks of Sec.~\ref{sec:jumps}. For $M>3$, summability along dyadic meshes and the positive H\"older modulus of Ref.~\cite[Sec.~F4]{Wen2026S} remain compatible with a nonzero probability of seeing a jump at any fixed sufficiently fine resolution, whereas for $M\le 3$ the subpower bound in Eq.~\eqref{eq:Ns} alone does not decide a $\limsup$ front set. These fixed-resolution increment and volume counts differ from counts of large scalar gradients in mean-gradient turbulence simulations~\cite[Figs.~1--5]{Iyer2018}.

\section{Fixed jumps and two simultaneous volume marks}
\label{sec:jumps}

The high-order instanton calculation of Balkovsky and Lebedev~\cite[Sec.~III]{BalkovskyLebedev1998} predicted saturation for large $d z_2$. At fixed dimension we use the exact transition~\cite{DA,Wen2026S}. What fraction of a joint moment comes from fixed-amplitude jumps? Raising the power of $X_s$ by two in Eq.~\eqref{eq:twosite_ub} and dividing by Eq.~\eqref{eq:twosite_lb} bounds the share from $X_s>h_1$ at any fixed even orders $p,q$ by
\begin{equation}
\label{eq:jump_share}
C h_1^{-2} (s/d)^{z_{p+2}-z_p} d^{z_{p+q+2}-z_{p+q}} \longrightarrow 0
\end{equation}
even at contact, because $z_{m+2} > z_m$ for every finite even $m$. The joint probability has a different exponent.

For any ball $B\subset\R^3$ and threshold $h>0$, define the pairwise volume-mark fraction
\begin{equation}
\label{eq:PB}
P_B(h) = |B|^{-2} \int_{B\times B} \ind_{\{|\theta(z)-\theta(z')| > h\}}\,dz\,dz'.
\end{equation}

\begin{theorem}[Joint jump probabilities]
\label{thm:jumps}
Let $R=|x-y|$. First assume $M < \infty$ (i.e., $1<\xi<2$).
\begin{enumerate}
\item \emph{Two-site absolute jumps.} Fix $h_1, h_2 > 0$, let $d = \max(s,t,R)\downarrow 0$, and set $J = \log(1/s)+\log(1/t)$. Uniformly over all unit vectors $e,f\in S^2$ (including identical, reversed and overlapping chords) and with no restriction on $s/t$,
\begin{equation}
\label{eq:jump2}
\Prob\{X_s(x,e)>h_1,\ X_t(y,f)>h_2\}=(st/d)^{M+o(1)},
\end{equation}
where the $o(1)$ error is relative to the logarithmic length $\log(d/(st)) \in [J/2, J]$.
\item \emph{Multi-site signed jumps and resolved steps.} Fix $m_0\ge 2$, positive thresholds $h_1,\dots,h_{m_0}$, and separated centers $x_1,\dots,x_{m_0}$ with $c R \le |x_i - x_j| \le C R$ ($i\ne j$) and lengths $s_i = o(R)$ as $R\downarrow 0$. Then
\begin{equation}
\label{eq:jumpm}
\Prob\bigl\{\text{all } X_{s_i}(x_i,e_i) > h_i\bigr\}
= \left[R \prod_{i=1}^{m_0} \frac{s_i}{R}\right]^{M + o(1)}.
\end{equation}
Furthermore, Eq.~\eqref{eq:jumpm} remains valid when one simultaneously specifies any sign pattern for $Y_{s_i}(x_i,e_i)$, constrains every sign-adjusted increment to lie in a common fixed open interval above $\max_i h_i$, and requires a resolved step at each baseline: bisecting the midpoint ball of radius $L_i s_i$ ($1\le L_i < \infty$ fixed) by the plane orthogonal to $e_i$, all but an arbitrarily small fixed positive volume fraction in each half agrees with its endpoint scalar value within an arbitrarily small fixed positive tolerance.
\item \emph{Simultaneous volume marks at two radii.} Fix $h_1, h_2 > 0$, $0 < c_1, c_2 < 1/2$, and $s\le t$ with $d = \max(R,t)\downarrow 0$ (including overlapping and concentric balls $x=y$). Then
\begin{equation}
\label{eq:volmark}
\begin{aligned}
&\Prob\{P_{B_s(x)}(h_1)>c_1,\ P_{B_t(y)}(h_2)>c_2\}\\
&\qquad=(st/d)^{M+o(1)}.
\end{aligned}
\end{equation}
\end{enumerate}
For $M = \infty$ ($0<\xi\le 1$), the probabilities in Eqs.~\eqref{eq:jump2}--\eqref{eq:volmark} decay faster than every power of the indicated bases.
\end{theorem}

Equation~\eqref{eq:jump2} contrasts sharply with moment fusion~\eqref{eq:twosite_ratio}. Take $t=s$ and $R = s^\lambda$ with $0<\lambda<1$: dividing Eq.~\eqref{eq:jump2} by the single-site probability $s^{M+o(1)}$ yields the conditional second-jump probability $s^{(1-\lambda)M+o(1)}$, which decays to zero as $s\downarrow 0$, whereas the fixed-order moment enhancement grows as $s^{-\lambda\alpha_{pq}}$. Similarly, in the regime ($R\le t$, $s\le t$), $d=t$ cancels $t$ in Eq.~\eqref{eq:jump2} and Eq.~\eqref{eq:volmark}, yielding $s^{M+o(1)}$. The joint event then has the same leading logarithmic cost as the smaller-scale event alone.

\subsection{Constructing simultaneous contrasts}
\label{sec:jumps_proof}

The upper bounds in Theorem~\ref{thm:jumps} follow directly from Markov's inequality applied to the global moment bounds~\eqref{eq:twosite_ub} and~\eqref{eq:globalub} at fixed large even orders (taking the spatial limit before letting order tend to infinity; for Eq.~\eqref{eq:volmark}, dividing $\E[P_{B_s}(h_1)P_{B_t}(h_2)]$ by $c_1 c_2$ and assigning leaf radii $2s, 2t$ keeps the effective distance comparable to $d$). The lower bounds require constructing simultaneous survival of actual contrasts through four coordinated steps (SM, Secs.~9.2--9.5, Eqs.~(38)--(42)).

\emph{1. A common passage for two labels (SM, Sec.~9.2, Eq.~(38)).} Consider a bounded number of probability measures with compact supports in a fixed bounded region of the initial anchor frame in units of $a$. Give each measure one of two labels. Require fixed positive clearances from the anchor and between opposite labels. For fixed $\eta>0$ and $0<c<1/8$, a deterministic duration $\tau r^g$ ($\tau>0$ selectable arbitrarily small) suffices to deliver at least $1-\eta$ of each measure to its assigned ball of radius $cr$ about $\pm re/2$ in the moving frame with probability at least
\begin{equation}
\label{eq:passage}
\exp\bigl[-M\log(r/a) - o(\log(r/a))\bigr] \qquad (a/r \to 0).
\end{equation}
On an entrance slab of duration $\sigma_2 b_0^g$, we choose the cubes before the strip width, then choose a grid translation from a finite list to lose mass $< \eta/4$ in boundary strips, expand radially around the anchor to clear obstacles, and steer each cube along disjoint tubes using curls of cutoff linear vector potentials. For a predictable drift $u_t$ compressed to duration $\sigma w^g$, Fourier scaling gives deterministic integrated energy $\int \|u_t\|^2 dt \le E_0 = C/\sigma$, whence $\E\exp(\frac{1}{2}\int \|u_t\|^2 dt) \le e^{E_0/2}$ supplies the exponential integrability for the finite-probe change of measure~\cite[Sec.~T3, Eq.~(T8), p.~26]{Wen2026S}, lifted to row statements via conditional probe independence~\cite[Sec.~T4, Eq.~(T18), p.~31]{Wen2026S}.

On the central slab from $b_0 = 2^{-n} b$ to $b = \lambda r$, we invoke the lossless dyadic minimizer of Ref.~\cite[Supplement~Sec.~3.3 and Sec.~F1, Eq.~(F4), pp.~21 and 34]{Wen2026S}. Draw an initial pair of mutually singular probability densities from the stationary marginal $\rho$ of the lossless minimizer at dyadic ratio $2$, independently of the reference kernels of law $\mathbb{P}_{\mathrm{ref}}^{(n)}$. Writing $A_n(x;\cD)$ for the lossless $n$-step passage event with initial and terminal pairs in a fixed strong-$L^1$ compact family $\cD$, for every $\nu>0$ and all large $n$,
\begin{equation}
\label{eq:stationary_draw}
\int \Prob_{\mathrm{ref}}^{(n)}\bigl(A_n(x;\cD)\bigr)\,\rho(dx)
\ge \frac{1}{2}\exp\bigl[-n(M\log 2 + \nu)\bigr].
\end{equation}
The two members of the pair are drawn jointly. Conditional on the central kernels $\omega$, integrate $p_n(\omega)=\int\ind_{A_n(x;\cD)}(\omega)\,\rho(dx)$. Tonelli gives Eq.~\eqref{eq:stationary_draw} for $\E_{\rm ref} p_n$; $p_n\le\ind_{B_n}$ for any central-kernel event $B_n$ implied by success.

Fresh slabs still have to connect these densities to the actual observations. A short exit control delivers the terminal pair to its targets using strong compactness. An independent smoothing slab of duration $\sigma_1 b_0^g$ before the central interval changes the initial densities little in mean $L^1$~\cite[Supplement Sec.~2.2, Eq.~(7), pp.~17--18]{Wen2026S}. By Eq.~\eqref{eq:rowL2} this gives two receiving neighborhoods for the entrance control. Choose $b_0/a$ in a fixed, sufficiently large dyadic range; steering the finite list of normalized pieces into these neighborhoods before averaging the smoothing error costs only a fixed conditional factor. Integrating out the draw then proves Eq.~\eqref{eq:passage}, since $n\log2=\log(r/a)+O(1)$.

\emph{2. Reverse Gaussian inequality (SM, Sec.~9.3).} Rubtsov~\cite[Lemmas~12.1--12.2, Proposition~12.3]{RubM} bounds the correlation of velocity increments in distant balls and derives one-step decorrelation for moving windows. We need a lower product bound for simultaneous rare events. For two balls of radius $b$ at distance $H\ge8b$, extend a solenoidal test field, after subtracting its center value, by taking the curl of a cutoff times its radial vector potential. Fourier duality in both variables bounds the one-step velocity correlation by $\rho=C(b/H)^g$ (SM, Eq.~(39)).

Let $J=\sum_i\log(1/s_i)$ for the original lengths. For a fixed number $m_1$ of local experiments of duration $\tau r^g$ with starts within $O(r)$ of anchors separated by at least $H$, and $b/r, H/b \ge J^B$ ($Bg>2$), each discretized Euler increment has joint block covariance $T \succeq \gamma\,\mathrm{diag}(T_{ii})$ with $\gamma = 1 - (m_1-1)\rho \ge 1/2$ (denoted $h$ in SM, Sec.~9.3, Eq.~(40)). Iterating the reverse Gaussian H\"older inequality of Ref.~\cite[Theorem~1(ii)]{Chen2013} backwards along the stopped Euler mesh (killing probes on exit and supplying independent local innovations after anchor approach within $H/2$) and passing to the continuous-time, $m\downarrow 0$, $\kappa\downarrow 0$ limit yields
\begin{equation}
\label{eq:revholder}
\E\prod_{i=1}^{m_1} U_i \ge \prod_{i=1}^{m_1} \bigl(\E[U_i^\gamma]\bigr)^{1/\gamma} - o(e^{-DJ})
\end{equation}
for every fixed $D>0$. Each $U_i\in[0,1]$ depends on a bounded number of row masses against continuous cutoffs in $[0,1]$ in the moving frame, with Lipschitz constant at most $\exp(C_0J)$ in the masses. The stopped martingale estimate bounds the expected fraction killed and the approach probability by $O(\exp[-cJ^{Bg}])$. This allows us to restore unrestricted lists before taking the limits and passing from probes to rows (SM, Eq.~(40)). For marginal events of log cost $O(J)$ the extra cost is $O(J\rho)=o(J)$.

\emph{3. Joining branches, overlapping chords, and final contrast (SM, Sec.~9.4, Eq.~(41)).} Use $d=R$ in Eq.~\eqref{eq:jumpm}, and $m_0=2$ for the two absolute tests. Among the $m_0+1$ candidates $d J^{-4jB}$ ($1\le j\le m_0+1$, $Bg>4$), choose an intermediate scale $r$ such that every length $s_i$ is either \emph{short} ($s_i \le r J^{-B}$) or \emph{long} ($s_i \ge r J^B$). Short branches run in parallel from $s_i$ to $r$ via Eqs.~\eqref{eq:passage} and~\eqref{eq:revholder} at total probability at least $\exp[-M\sum_{i\ \mathrm{short}}\log(r/s_i) - o(J)]$, while unconditional martingale bounds make large guide or long-probe errors negligible compared to this probability. Between $r$ and $d$ there remain only $n = O(1+\log J)$ dyadic octaves; stepwise controlled doublings with $\sigma = (1+\log J)^{-6}$ enlarge each working pair at negligible total logarithmic cost $O(n/\sigma) = o(J)$.

For separated centers in Eq.~\eqref{eq:jumpm}, all cores reach mutual separation at scale $c_0 d$, so every sign can be prescribed independently. For two overlapping absolute chords in Eq.~\eqref{eq:jump2} ($u\le v$, $v\ge c_0 d$), if $u<\varepsilon v$, double only the shorter pair up to $[\varepsilon v, 2\varepsilon v]$; this gives an intra-pair separation $\ge \delta_* d$ for each pair inside a bounded $d$-box without requiring a cross-pair gap. If $u\ge\varepsilon v$ the desired separation already holds. Tiling the box by cubes of diameter $< \delta_* d/3$ and partitioning retained cells by the signs of the two signed endpoint differences $a_j, b_j$, a four-class pigeonhole check finds a single binary cell partition whose chosen set $A$ satisfies both $|a(A)| \ge 1/5 - O(\eta)$ and $|b(A)| \ge 1/5 - O(\eta)$ simultaneously---even for reversed chords. In this absolute case choose the older unit-scale contrast in a bounded interval above $10\max(h_1,h_2)$. For separated signed tests use an interior subinterval of the specified common interval. Each has positive probability by conditional Gaussianity and $S_2(1)>0$. One final passage from $d$ to 1 and small total young-forcing variance suffice in both cases. The total charged length is $\log(1/d)+\sum_i\log(d/s_i)+o(J)$, giving Eqs.~\eqref{eq:jump2} and~\eqref{eq:jumpm}.

\emph{4. Simultaneous ball volume marks (SM, Sec.~9.5, Eq.~(42)).} When $t/R\to 0$, Eq.~\eqref{eq:volmark} follows by imposing the two separated resolved steps in Eq.~\eqref{eq:jumpm}. Otherwise $t \ge c_0 d$ along a subsequence: choose a single dividing plane through both ball centers (arbitrary through the common center if $x=y$), discard a central strip of half-width $\delta a$ in each ball ($a=s,t$), and assign the \emph{same} label to each side of the plane in both balls. Each trimmed half retains volume fraction at least $1/2 - 3\delta/4$, so driving the good volume fraction on each side above $b_i$ with $2b_i^2 > c_i$ ensures $P_{B_a}(h_i) > c_i$. When $s/t \to 0$, placing a guide at the small center inside the strip, running Eq.~\eqref{eq:passage} (if $s$ is short) and controlled doublings (up to $[\varepsilon t, 2\varepsilon t]$) with target displacements normal to the plane keeps the large trimmed halves on their own sides at normal distance at least $\delta t/4$. One final common passage from $d$ to $1$ delivers both balls simultaneously, proving Eq.~\eqref{eq:volmark}. Compatibility in overlapping or concentric balls comes from choosing this shared dividing plane, rather than imposing arbitrary incompatible signs on overlapping baselines. The numbers of branches in Eq.~\eqref{eq:jumpm} and radii in Eq.~\eqref{eq:volmark} are fixed.

\section{Discussion}
\label{sec:discussion}

For two repeated even powers, knowledge of the single-site exponents fixes the dependence on $s,t,R$ up to a positive constant. A tree of more general observations retains information about shape at each merger. In particular, knowing the exact signed covariance of a small triangle does not recover the translation of its three midpoints relative to a distant chord. Determining the next angular contributions at such zeros and at odd-order groups would go beyond the leading projection.

The measurement matters even for positive observables. A moment average on a mesh can converge to exactly the same random mass as a continuum observation. Fixed jumps, though negligible in each fixed-order moment, have a joint logarithmic cost given by the lengths of their separate histories and a single shared history. The two-radius law concerns simultaneous observations at prescribed locations; recurrence at the same center over infinitely many scales requires additional estimates.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25855941/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25855941}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}